\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,
  urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\Z}{\mathcal Z}
\allowdisplaybreaks[1]
\title[Quadratic sums of Catalan transforms]{Quadratic sums of Catalan transforms of dual binomial sequences}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher}
\makeatletter
\let\setresearchauthors\@setauthors
\renewcommand{\@setauthors}{\setresearchauthors
  \par\nobreak\vskip-2pt\centerline{\normalfont\small\itshape Research Manuscript}\nobreak\vskip1pt}
\makeatother
\date{December 26, 2026}
\hypersetup{pdftitle={Quadratic sums of Catalan transforms of dual binomial sequences},pdfauthor={Santiago Pineda Montoya and Vedran Men{\dj}u\v{s}i\'c}}
\begin{document}
\begin{abstract}
Dividing the coefficients of a dual binomial sequence by their successor indices turns its transform into a running average. We give two exact quadratic identities for this average at arbitrary length. At an odd prime the weighted square sum is determined modulo the fourth power of the prime by two endpoint values. The unweighted sum reduces to a known dual square sum. We obtain a parameter family over the $p$-adic integers and deduce the eight congruences of Z.-W. Sun's Conjecture~6.13.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{intro}
Z.-W. Sun \cite[Conjecture~6.13, p.~32]{sun} asks for two square sums at each of four negative bases. The inner transforms contain a factor $1/(j+1)$, which is singular at the last index when the truncation length is prime. Its effect persists in both requested precisions. A running average removes this apparent singularity and exhibits a shared correction term.

For a parameter $x$ set $c=-x(1+x)$ and define
\begin{equation}\label{def}
 A_j=\binom{x}{j}\binom{-1-x}{j},\qquad
 G_n=\sum_{j=0}^n(-1)^j\binom nj A_j,\qquad
 V_n=\sum_{j=0}^n(-1)^j\binom nj\frac{A_j}{j+1}.
\end{equation}
Use polynomial binomial coefficients, with $\binom{x}{0}=1$. The first transform is Sun's $s_n(x)$. The polynomials $V_n$ are defined by \eqref{def} throughout, independently of other uses of this letter. At length $N\ge1$ put
\[
 \Z_N=\sum_{n=0}^{N-1}G_n^2,\quad
 \V_N=\sum_{n=0}^{N-1}V_n^2,\quad
 \W_N=\sum_{n=0}^{N-1}(n+1)V_n^2 .
\]
Long, Osburn and Swisher \cite[Theorem~2, (2)]{los} proved the Kimoto--Wakayama congruence for $\Z_p$ at $x=-1/2$. Chen Wang and Sheng-Jie Wang \cite[Theorem~1.1]{ww} proved Sun's general congruence for $\Z_p$ when $p>3$ and $x\ne-1/2$. Z.-H. Sun \cite[Corollary~5.1]{zh} gives another proof away from the central residue using recurrence identities. We use these results only to evaluate the unweighted input. The weighted formula below follows directly from the recurrence and endpoint expansions.

\subsection*{Main results}
\begin{introtheorem}[Two endpoint identities]\label{A}
Let $N\ge1$ be an integer, $x$ an element of a field of characteristic zero and $c=-x(1+x)\ne0$. For \eqref{def} write $P=G_N$, $R=G_{N-1}$ and $H=N^2(R-P)$. Then
\begin{align}
 c^2\V_N&=c\Z_N-PH,\label{A1}\\
 c^2\W_N&=\frac{cN^2}2PR-NPH+\frac{c+1}{2c}H^2.\label{A2}
\end{align}
\end{introtheorem}
See \hyperref[proofA]{the proof in Section~\ref*{proofA}}. The second identity has no interior square sum.

\begin{introtheorem}[A parameter family]\label{B}
Let $p$ be an odd prime and $x\in\Zp$ with $c=-x(1+x)\in\Zp^\times$. Let $s$ be the integer in $[0,p-1]$ congruent to $x$ modulo $p$, and put
\[
 \delta=(x-s)/p,\quad e=(-1)^s,\qquad u=1+\delta(1+\delta),\qquad
 Q=\frac{u(u-e)}{c^2}.
\]
For the transforms in \eqref{def},
\begin{align}
 \V_p&\equiv \Z_p/c+p^2Q\pmod{p^3},\label{B1}\\
 \W_p&\equiv p^2eu/(2c)+p^3Q\pmod{p^4}.\label{B2}
\end{align}
For $p>3$ the input in \eqref{B1} is given by
\begin{equation}\label{Z}
 \Z_p\equiv
 \begin{cases}
 e,&s=(p-1)/2,\\
 ep(1+2\delta)/(1+2x),&s\ne(p-1)/2
 \end{cases}\pmod{p^3}.
\end{equation}
For $p=3$ one may use $\Z_3=1+(1-c)^2+(1-3c/2+c^2/4)^2$.
\end{introtheorem}
The \hyperref[proofB]{proof in Section~\ref*{proofB}} explains why the two first-order harmonic terms in the product $PR$ cancel.

\begin{introcorollary}[Sun's four bases]\label{C}
For $d=2,3,4,6$, let $x=-1/d$, $c=(d-1)/d^2$, $u=1-c$. For each prime in the range indicated below, take $e,Z$ from the same row. Symbols with denominator $p$ are Legendre symbols.
\[
\begin{array}{c|c|c|c|c}
d&\text{range}&e&Z&u/c\\ \hline
2&p>2&(\frac{-1}p)&(\frac{-1}p)&3\\
3&p>3&(\frac{-3}p)&p&7/2\\
4&p>3&(\frac{-2}p)&p(\frac2p)&13/3\\
6&p>5&(\frac{-1}p)&p(\frac3p)&31/5
\end{array}
\]
With $V_n$ given by \eqref{def}, the two conclusions in each row are
\[
 \V_p\equiv\frac Zc+\frac{p^2u(u-e)}{c^2}\pmod{p^3},\qquad
 \W_p\equiv\frac{p^2eu}{2c}+\frac{p^3u(u-e)}{c^2}\pmod{p^4}.
\]
\end{introcorollary}
Section~\ref{proofC} identifies each binomial numerator and proves the sign table. In particular, $u$ in Theorem~\ref{B} is determined by a residue lift. The equality $u=1-c$ in Corollary~\ref{C} uses the four specified denominators.

\section{Proof strategy and dependencies}
The difference of two successive transforms gives the entire running sum. A quadratic expression in the transform and this sum then telescopes. Figure~\ref{fig} separates the role of the known square sum from that of the endpoint calculation.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={align=center,font=\small},
box/.style={draw,rounded corners=2pt,inner sep=5pt,text width=40mm},
main/.style={box,thick,fill=gray!10},
external/.style={box,draw=citeblue,dashed},
arr/.style={-{Stealth[length=2.2mm]},semithick}]
\node[box] (r) at (0,0) {Lemma~\ref{run}\\Running sum};
\node[box] (m) at (0,-1.65) {Lemma~\ref{flux}\\Quadratic difference};
\node[main] (a) at (0,-3.3) {Theorem~\ref{A}\\Exact sums};
\node[box] (h) at (5.4,0) {Lemma~\ref{harm}\\Finite harmonic sums};
\node[box] (p) at (5.4,-1.65) {Lemma~\ref{end}\\Two endpoints};
\node[external] (z) at (10.6,-3.3) {Known $\Z_p$\\\cite{los,ww}, also \cite{zh}};
\node[main] (b) at (5.4,-4.95) {Theorem~\ref{B}\\Prime length};
\node[main] (c) at (5.4,-6.6) {Corollary~\ref{C}\\Four specializations};
\draw[arr] (r)--(m);\draw[arr] (m)--(a);
\draw[arr] (r.west)--++(-.42,0)|-(a.west);
\draw[arr] (h)--(p);\draw[arr] (p)--(b);
\draw[arr] (a.south)|-(b.west);\draw[arr] (z.south)|-(b.east);
\draw[arr] (b)--(c);
\end{tikzpicture}
\caption{Thin boxes indicate internal lemmas, bold boxes the principal statements and the dashed box external evaluations. Only \eqref{Z} uses the dashed input.}\label{fig}
\end{figure}

\section{Summation at arbitrary length}\label{proofA}
Write $H_{-1}=0$ and $H_n=(n+1)^2(G_n-G_{n+1})$ for $n\ge0$. All formulas in this section are identities over the field of Theorem~\ref{A}.

\begin{lemma}\label{run}
For every $n\ge0$,
\[
 H_n=c(n+1)V_n=c\sum_{j=0}^nG_j,\qquad H_n-H_{n-1}=cG_n .
\]
\end{lemma}
\begin{proof}
The binomial sum $\sum_{i=j}^n\binom ij=\binom{n+1}{j+1}$ gives the running average formula. By Pascal's identity,
\[
 G_n-G_{n+1}=\sum_{j=0}^n(-1)^j\binom nj A_{j+1}.
\]
Multiply by $n+1$ and use
$(n+1)\binom nj=(j+1)(\binom nj+\binom n{j+1})$.
The new coefficient of $(-1)^j\binom nj$ is
\[
 (j+1)A_{j+1}-jA_j
 =\left(\frac{j^2+j+c}{j+1}-j\right)A_j
 =\frac{c}{j+1}A_j ,
\]
where the first equality follows from \eqref{def}, including $j=0$. This proves the assertion after multiplication by $n+1$ and subtraction at consecutive indices.
\end{proof}

\begin{lemma}\label{flux}
With the endpoints of Theorem~\ref{A},
\[
 M:=\sum_{n=0}^{N-1}(2n+1)G_n^2=N^2PR+H^2/c.
\]
\end{lemma}
\begin{proof}
Put $F_n=n^2G_n^2+G_nH_{n-1}+H_{n-1}^2/c$. Insert
$G_{n+1}=G_n-H_n/(n+1)^2$ and $H_{n-1}=H_n-cG_n$.
The changes of the three terms are respectively
\[
 (2n+1)G_n^2-2G_nH_n+\frac{H_n^2}{(n+1)^2},\quad
 cG_n^2-\frac{H_n^2}{(n+1)^2},\quad
 2G_nH_n-cG_n^2.
\]
They add to the summand. At the endpoints $F_0=0$ and
$F_N=N^2P^2+PH+H^2/c=N^2PR+H^2/c$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{A}]
By Lemma~\ref{run}, $c^2V_n^2=H_n(G_n-G_{n+1})$.
Summing and moving the index of $G_{n+1}$ up by one gives
$c^2\V_N=\sum_{n<N}G_n(H_n-H_{n-1})-PH$, proving \eqref{A1}.
With the factor $n+1$ the same shift gives
\[
 c^2\W_N=c\sum_{n<N}(n+1)G_n^2+
 \sum_{n=1}^NG_nH_{n-1}-(N+1)PH .
\]
Use $2G_n(G_{n-1}-G_n)=G_{n-1}^2-G_n^2-(G_{n-1}-G_n)^2$.
Multiplying by $n^2$ and summing from $1$ to $N$ shows that twice the middle sum is $M-N^2P^2-c^2\V_N$. The first sum without $c$ is $(M+\Z_N)/2$. Thus \eqref{A1} cancels $\Z_N$, leaving
\[
 c^2\W_N=\frac{c+1}{2}M-(N+1/2)PH-N^2P^2/2 .
\]
Substitute Lemma~\ref{flux} and $PH=N^2(PR-P^2)$. This gives \eqref{A2} and completes Theorem~\ref{A}.
\end{proof}

\section{The two endpoints at prime length}\label{proofB}
Keep the notation of Theorem~\ref{B}. Write $L_j=\sum_{i=1}^j1/i$ and $L_0=0$. The integer $s$ satisfies $1\le s\le p-2$, since $c$ is a unit. Set
$b_j=(-1)^j\binom sj\binom{s+j}j$ for $0\le j\le s$.

\begin{lemma}\label{harm}
Over the rationals one has
\[
 \sum_{j=0}^s b_j=e,\qquad
 \sum_{j=0}^s b_j L_j=2eL_s,\qquad
 \sum_{j=1}^s b_j/j=-2L_s .
\]
\end{lemma}
\begin{proof}
For a variable $t$ let $(t)_j=t(t+1)\cdots(t+j-1)$, with empty product one. The finite Chu--Vandermonde identity gives
\[
 \sum_{j=0}^s b_j\,\frac{j!}{(1+t)_j}
 =\frac{(t-s)_s}{(1+t)_s}.
\]
Indeed, multiply by $\binom{t+s}s$ to obtain the coefficient of $z^s$ in $(1+z)^{-s-1}(1+z)^{t+s}$, which is $\binom{t-1}s$.
Evaluate and differentiate at $t=0$. The derivative of $j!/(1+t)_j$ is $-L_j$ there and the logarithmic derivative of the right side is $-2L_s$.
For the last sum use
\[
 \sum_{j=0}^s \frac{b_j}{t+j}
 =\frac1t\prod_{i=1}^s\frac{i-t}{i+t}.
\]
Both sides vanish at infinity and have residue one at zero. At $-j$, $1\le j\le s$, the right side has residue
$-2\prod_{1\le i\le s,\,i\ne j}(i+j)/(i-j)=b_j$.
Their difference is therefore the zero polynomial. Compare constant terms at zero.
\end{proof}

\begin{lemma}\label{end}
At $N=p$ the endpoints have residues
\[
 R\equiv e(1-2pL_s),\qquad P\equiv u(1+2pL_s)\pmod{p^2}.
\]
\end{lemma}
\begin{proof}
Consider the polynomial $F(X)=\sum_{j<p}\binom Xj\binom{-1-X}j$ over $\Zp$.
At $s$ it takes the value $e$ by Lemma~\ref{harm}. At $s-p$ use $F(X)=F(-1-X)$ and the integer $p-1-s$, whose parity is that of $s$.
The monic product $(X-s)(X-s+p)$ divides $F(X)-e$ over $\Zp$. Indeed, after the first division the quotient still vanishes at $s-p$ since $\Zp$ has no zero divisors. Consequently $F(x)\equiv e\bmod p^2$.
For $j<p$, $A_j\bmod p$ is $b_j$ through $s$ and zero afterwards. Since
$(-1)^j\binom{p-1}j=\prod_{i=1}^j(1-p/i)\equiv1-pL_j\bmod p^2$,
the second identity in Lemma~\ref{harm} yields the assertion for $R$.

For $P$ we must also evaluate $A_p$. Removing the factor $x-s=p\delta$ gives
\[
 \binom xp=\frac{(-1)^s\delta}{\binom{p-1}s}
 \prod_{\substack{0\le i<p\\i\ne s}}\left(1+\frac{p\delta}{s-i}\right)
 \equiv\delta(1+pL_s)\pmod{p^2}.
\]
The sum of the reciprocals in the product is $L_s-L_{p-1-s}\equiv0\bmod p$, by pairing $i$ and $p-i$. This computation also applies when $\delta$ is zero. Replace $s,\delta$ by $p-1-s,-1-\delta$ in the second factor of $A_p$. Thus
\[
 A_p\equiv-\delta(1+\delta)(1+2pL_s)\pmod{p^2}.
\]
The inner indices of $G_p$ use $(-1)^j\binom pj\equiv-p/j\bmod p^2$ for $1\le j<p$. At $j=p$ the sign is negative. Hence
\[
 P\equiv1-A_p-p\sum_{j=1}^s b_j/j
 \equiv(1+\delta(1+\delta))(1+2pL_s)\pmod{p^2},
\]
as asserted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{B}]
Lemma~\ref{end} yields $PR\equiv eu\bmod p^2$ and $PH\equiv p^2u(e-u)\bmod p^3$. Since $H\in p^2\Zp$ and $2c$ is a unit, the term with $H^2$ in \eqref{A2} is zero modulo $p^4$. Substitution in Theorem~\ref{A} proves \eqref{B1} and \eqref{B2}. In particular the term $j=p-1$ in $V_{p-1}$ has been retained. Integrality also follows directly because both binomial factors in $A_{p-1}$ vanish modulo $p$.

For $p>3$ and $x\ne-1/2$, apply \cite[Theorem~1.1, (1.3)]{ww}, using $\binom{x+j}j=(-1)^j\binom{-1-x}j$ to identify the sequence. When $s=(p-1)/2$, the numerator $p+2(x-s)$ is exactly $1+2x$. At $x=-1/2$, the series in \cite[Theorem~2, (2)]{los} is $G_n$ because $(-n)_j/j!=(-1)^j\binom nj$. This gives the same sign, including $p=3$. For the other residues the denominator in \eqref{Z} is a unit. Finally the displayed expression for $\Z_3$ follows from $A_1=c$ and $A_2=c(c+2)/4$. This proves Theorem~\ref{B}.
\end{proof}

\section{Four specializations}\label{proofC}
Let $C_j=\binom{2j}j/(j+1)$ be the $j$th Catalan number. For $x=-1/d$, one has
\[
 \frac{(-1)^j A_j}{j+1}=
 \begin{cases}
 \binom{2j}j C_j/(-16)^j,& d=2,\\
 \binom{3j}j C_j/(-27)^j,& d=3,\\
 \binom{4j}{2j} C_j/(-64)^j,& d=4,\\
 \binom{6j}{3j}\binom{3j}j/((j+1)(-432)^j),& d=6 .
 \end{cases}
\]
After removing $(-1)^j/(j+1)$ each right side starts at one. Cancelling successive factorials gives in order the ratios
\[
 \frac{(2j+1)^2}{4(j+1)^2},\quad
 \frac{(3j+1)(3j+2)}{9(j+1)^2},\quad
 \frac{(4j+1)(4j+3)}{16(j+1)^2},\quad
 \frac{(6j+1)(6j+5)}{36(j+1)^2}.
\]
Each is $(j^2+j+c)/(j+1)^2$, as required by \eqref{def}.

\begin{proof}[Proof of Corollary~\ref{C}]
The stated bounds make $d$ and $d-1$ units. For $d>2$ one has $p\equiv 1$ or $-1\bmod d$. In the first case $s=(p-1)/d$, $\delta=-1/d$. In the second $s=((d-1)p-1)/d$, $\delta=-(d-1)/d$. Thus $u=1-c$ and $(1+2\delta)/(1+2x)$ equals $1$ and $-1$ respectively. For $d=2$ we have $s=(p-1)/2$, $\delta=-1/2$ and $u=3/4$.
For clarity the character calculation for the other rows is
\[
\begin{array}{c|c|c|c}
 d& p\bmod 2d &e& Z/p\\ \hline
 3&1,5&+,-&+,+\\
 4&1,3,5,7&+,+,-,-&+,-,-,+\\
 6&1,5,7,11&+,+,-,-&+,-,-,+
\end{array}
\]
Here signs stand for $1,-1$. The supplementary laws and quadratic reciprocity identify the signs in Corollary~\ref{C}. Substituting in Theorem~\ref{B} gives the two conclusions for each row. In particular the four values of $Q$ are
\[
 3(3-4e),\qquad 7(7-9e)/4,\qquad
 13(13-16e)/9,\qquad 31(31-36e)/25 .
\]
Together with the four coefficient identities this proves Corollary~\ref{C} in the form of \cite[Conjecture~6.13]{sun}.
\end{proof}

\section{Examples and limits}
For $p=3$, $x=-1/2$, one has $(V_0,V_1,V_2)=(1,7/8,51/64)$. Thus
$\V_3\equiv23\bmod 27$ and $\W_3\equiv27\bmod81$. The last summand of $V_2$ is $3/64$. Removing it changes the first residue. For an integral parameter outside the four rows, $x=1$ gives $G_n=1+2n$, $V_n=1+n$, and $\W_p=p^2(p+1)^2/4$, consistent with $e=-1$, $u=1$, $c=-2$.

The exact identities apply to any length. Extending the weighted prime congruence to prime powers would require finer endpoint estimates. When $c$ is a nonunit, division by $c^2$ in \eqref{A2} loses precision and the displayed argument does not give a uniform fourth digit. At $x=0,-1$ all transforms equal one, so the two sums are $N$ and $N(N+1)/2$.

\section{Code and reproducibility}

The code, exact-arithmetic output records and computational certificates
for this manuscript are deposited in the common reproducibility archive
\cite{zenodoR5}, DOI
\href{https://doi.org/10.5281/zenodo.25674100}{10.5281/zenodo.25674100}.
The archive's \path{PAPER_INDEX.csv} identifies the scripts and their
matching recorded outputs for this paper. The files are located in \path{Reproducibility/R2/code}.
The root \path{README.md} and the README in each calculation directory
give replay instructions, required software, the role of the finite
checks and the optional CUDA configuration. The archive distinguishes
calculations used in proofs from numerical diagnostics and retained
historical tests. The SHA-256 manifest identifies the exact deposited
files. Finite prime sweeps are not substitutes for arguments valid at
all primes.

The accompanying Python script
\href{https://github.com/sapinedamo/supercongruences-atlas/blob/main/tools/check_catalan82.py}{\texttt{check\_catalan82.py}}
uses direct rational binomial coefficients to test both exact identities, the endpoint expansions, all admissible small residue lifts in its grid and the four specializations. Run it with Python 3.10 or later, with assertions enabled. It uses the standard library, deterministic inputs and integer divisibility after cancellation. These finite tests are independent of any digit-transfer computation.

\section*{Provenance}
OpenAI ChatGPT and Codex assisted in developing the argument, checking the literature, drafting the text and running exact arithmetic tests. The manuscript is a research draft awaiting human review. No formal verification or claim of first publication is made.

\end{document}